\documentclass[final,3p,times]{elsarticle}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{url}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{mathtools}
\usepackage{microtype}

\theoremstyle{plain}
\newtheorem{Theorem}{Theorem}[section]
\newtheorem{Lemma}[Theorem]{Lemma}
\newtheorem{Proposition}[Theorem]{Proposition}
\newtheorem{Corollary}[Theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{Remark}[Theorem]{Remark}

\journal{Hexagon}

\begin{document}

\begin{frontmatter}

\title{Class Numbers of Imaginary Quadratic Orders in the Polynomial Hierarchy}

\author{Frank Vega}

\address{Information Physics Institute, 840 W 67th St, Hialeah, FL 33012, USA}

\ead{vega.frank@gmail.com}

\begin{abstract}
For $d \geq 3$ with $-d \equiv 0, 1 \pmod 4$, let $h(-d)$ be the number of classes of primitive positive definite binary quadratic forms of discriminant $-d$. We prove that $d \mapsto h(-d)$ is computable in deterministic polynomial time with an oracle for a language in the second level $\Sigma_2^{\text{P}}$ of the polynomial hierarchy. The proof uses only reduction theory of binary quadratic forms, Lagrange's theorem and Hermite normal forms; it does not assume the generalized Riemann hypothesis, does not take a generating set of the class group as input, and uses no randomness. A $\Sigma_2^{\text{P}}$ oracle finds a generating set of $O(\log d)$ forms, and an NP oracle then determines the lattice of relations, whose index is $h(-d)$. Consequently, if $\text{P} = \text{NP}$, class numbers of imaginary quadratic fields are computable in polynomial time. As an application, the number $D_n$ of representations of $n$ by the ternary form $8x^2 + 2y^2 + 16z^2$ in Tunnell's congruent number criterion equals $2h(-4n)$ for square-free $n \equiv 2 \pmod 8$ and vanishes for square-free $n \equiv 6 \pmod 8$; hence $D_n$ lies in $\text{FP}^{\Sigma_2^{\text{P}}}$ on even square-free $n$, and an exact counting reduction from $\#\text{SAT}$ to $D_n$ would collapse the polynomial hierarchy to $\Delta_3^{\text{P}}$.
\end{abstract}


\end{frontmatter}


\section{Introduction}

For an integer $d \geq 3$ with $-d \equiv 0, 1 \pmod 4$, let $h(-d)$ be the number of $\text{SL}_2(\mathbb{Z})$-classes of primitive positive definite binary quadratic forms of discriminant $-d$; when $-d$ is a fundamental discriminant, $h(-d)$ is the class number of $\mathbb{Q}(\sqrt{-d})$. Computing $h(-d)$ from the binary encoding of $d$ is a classical problem of computational number theory. Shanks's baby-step giant-step method and its refinements compute it in time exponential in $\log d$ \cite{cohen1993course}; under the generalized Riemann hypothesis (GRH), Hafner and McCurley gave a subexponential algorithm \cite{hafner1989rigorous}; and under GRH the class group is generated by forms of norm $O(\log^2 d)$ \cite{bach1990explicit}, so that Watrous's quantum algorithm for the order of a solvable black-box group \cite{watrous2001quantum} computes $h(-d)$ in quantum polynomial time.

The form class group $\text{Cl}(-d)$ is an abelian group whose elements have unique polynomial-size encodings, the reduced forms, and whose operation is computable in polynomial time. For black-box groups given by a list of generators, Babai and Szemer\'{e}di \cite{babai1984complexity} proved that membership lies in NP, and Babai \cite{babai1992bounded} proved that order verification lies in $\text{AM} \cap \text{coAM}$. These results take a generating set as part of the input. No small generating set of $\text{Cl}(-d)$ is known to be computable without GRH.

In this paper we prove that $d \mapsto h(-d)$ is computable in deterministic polynomial time with an oracle for a language in $\Sigma_2^{\text{P}}$ (Theorem \ref{thm:classnumber_sigma2}). The proof is elementary: it uses only reduction theory of binary quadratic forms, Lagrange's theorem, and Hermite normal forms of integer matrices. It does not assume GRH, does not take a generating set as input, and uses no interactive proofs or randomness. Its consequences are the following.

\begin{enumerate}
\item If $\text{P} = \text{NP}$, then class numbers of imaginary quadratic orders are computable in deterministic polynomial time (Corollary \ref{cor:pnp}).
\item Let $D_n$ be the number of representations of $n$ by the ternary form $8x^2 + 2y^2 + 16z^2$ that appears in Tunnell's congruent number criterion \cite{tunnell1983}. For square-free $n \equiv 2 \pmod 8$ one has $D_n = 2h(-4n)$ (Proposition \ref{prop:classnumber}), and $D_n = 0$ for square-free $n \equiv 6 \pmod 8$ (Lemma \ref{lem:local_vanishing}). Hence $n \mapsto D_n$ on even square-free $n$ lies in $\text{FP}^{\Sigma_2^{\text{P}}}$ (Corollary \ref{cor:tunnellcount}).
\item An exact counting reduction from $\#\text{SAT}$ to $D_n$, computable in polynomial time with an NP oracle, would imply $\#\text{P} \subseteq \text{FP}^{\Sigma_2^{\text{P}}}$ and, by Toda's theorem \cite{toda1991pp}, the collapse of the polynomial hierarchy to $\Delta_3^{\text{P}}$ (Theorem \ref{thm:nogo}). Thus, unless the polynomial hierarchy collapses, Tunnell's count $D_n$ cannot carry $\#\text{P}$-hardness, although it is a $\#\text{P}$ function of $n$.
\end{enumerate}

Section \ref{sec:prelim} fixes notation. Section \ref{sec:main} proves the main theorem and its first consequences. Section \ref{sec:tunnell} applies it to Tunnell's count. Section \ref{sec:related} relates the results to prior work, and Section \ref{sec:conclusion} concludes.

\section{Preliminaries}\label{sec:prelim}

For a positive integer $m$ we write $\ell(m) = \lfloor \log_2 m \rfloor + 1$ for its bit length, and $\ell(0) = 1$; $|x|$ denotes the length of a string $x$, $|b|$ the absolute value of an integer $b$, and $|G|$ the order of a finite group $G$. The empty string is denoted by $\varepsilon$. $\Sigma_2^{\text{P}} = \text{NP}^{\text{NP}}$ and $\Delta_3^{\text{P}} = \text{P}^{\Sigma_2^{\text{P}}}$ are levels of the polynomial hierarchy PH; for a class $\mathcal{C}$ of languages, $\text{FP}^{\mathcal{C}}$ is the class of functions computable in deterministic polynomial time with an oracle for a language in $\mathcal{C}$. If $\text{P} = \text{NP}$, then $\text{PH} = \text{P}$, so $\text{FP}^{\text{NP}} = \text{FP}^{\Sigma_2^{\text{P}}} = \text{FP}$. A function $f: \{0,1\}^* \to \mathbb{N}$ is in $\#\text{P}$ if $f(x)$ is the number of strings $y$ of length $p(|x|)$ accepted by a polynomial-time verifier $V(x,y)$, for some polynomial $p$ \cite{valiant1979complexity,valiant1979enumeration}; $\#\text{SAT}$, the number of satisfying assignments $\#\varphi$ of a Boolean formula $\varphi$, is $\#\text{P}$-complete under parsimonious reductions \cite{arora2009computational}.

$H(d)$ denotes the Hurwitz class number, which counts all, not necessarily primitive, classes of positive definite binary forms of discriminant $-d$, weighted by $1/2$ and $1/3$ for classes of forms equivalent to multiples of $x^2 + y^2$ and $x^2 + xy + y^2$ respectively, and which is zero unless $-d \equiv 0, 1 \pmod 4$ \cite{bringmann2022class}. For a fundamental discriminant $-d < -4$ one has $H(d) = h(-d)$.

\begin{Lemma}[Prefix search]\label{lem:prefix}
Let $N \geq 0$ be an integer and $W \subseteq \{0,1\}^N$. Suppose that an oracle decides, for every binary string $w$ of length at most $N$, whether some element of $W$ has prefix $w$. Then $N + 1$ oracle queries suffice either to determine that $W = \emptyset$ or to output an element of $W$.
\end{Lemma}

\begin{proof}
Query $w = \varepsilon$; if the answer is negative, then $W = \emptyset$. Otherwise repeat $N$ times: query $w0$, and replace $w$ by $w0$ if the answer is positive and by $w1$ if it is negative. Throughout, some element of $W$ has prefix $w$: this holds at the start, and an element of $W$ of length $N$ with prefix $w$, where $|w| < N$, has prefix $w0$ or prefix $w1$, so if no element of $W$ has prefix $w0$ then some element has prefix $w1$. After $N$ rounds $|w| = N$, and the only string of length $N$ with prefix $w$ is $w$ itself, so $w \in W$.
\end{proof}

\begin{Lemma}[Triangular reduced basis]\label{lem:hnf}
Let $t \geq 1$ and let $\Lambda \subseteq \mathbb{Z}^t$ be a subgroup of finite index $h$. Then $\Lambda$ has a basis $b_1, \ldots, b_t$ such that, writing $b_i = (b_{i1}, \ldots, b_{it})$, one has $b_{ij} = 0$ for $j > i$, $b_{ii} = \delta_i \geq 1$, $0 \leq b_{ij} < \delta_j$ for $j < i$, and $\delta_1 \cdots \delta_t = h$. In particular every entry $b_{ij}$ lies in $[0, h]$.
\end{Lemma}

\begin{proof}
This is the row-style, lower triangular Hermite normal form of $\Lambda$: the basis vectors are the rows of the matrix $(b_{ij})$, and each entry below the diagonal is reduced modulo the diagonal entry of its column. For $0 \leq i \leq t$ let $\Lambda_i$ be the set of vectors of $\Lambda$ whose coordinates of index greater than $i$ vanish, so $\Lambda_0 = \{0\}$ and $\Lambda_t = \Lambda$. Since $\Lambda$ has index $h$, $h e_i \in \Lambda_i$ for the $i$-th unit vector $e_i$, so the set of $i$-th coordinates of the vectors of $\Lambda_i$ is a nonzero subgroup $\delta_i\mathbb{Z}$ of $\mathbb{Z}$ with $\delta_i \geq 1$. Choose $b_i \in \Lambda_i$ with $i$-th coordinate $\delta_i$. If $x \in \Lambda_i$, its $i$-th coordinate is $q\delta_i$ for some integer $q$, and $x - qb_i \in \Lambda_{i-1}$; by induction on $i$, $b_1, \ldots, b_i$ generate $\Lambda_i$, and they are linearly independent because the matrix with rows $b_1, \ldots, b_t$ is lower triangular with nonzero diagonal. Hence $b_1, \ldots, b_t$ is a basis of $\Lambda$, and $h = [\mathbb{Z}^t : \Lambda]$ equals the absolute value of the determinant of this matrix, which is $\delta_1 \cdots \delta_t$. Now, for $i = 2, \ldots, t$ and then for $j = i-1, i-2, \ldots, 1$, replace $b_i$ by $b_i - qb_j$, where $q = \lfloor b_{ij}/\delta_j \rfloor$. This brings $b_{ij}$ into $[0, \delta_j)$ and changes only the coordinates of $b_i$ of index at most $j$, so the coordinates of index greater than $j$ that have already been reduced, and the diagonal entry $\delta_i$, are unchanged. The vectors still form a basis of $\Lambda$, because each step adds an integer multiple of one basis vector to another. Finally $1 \leq \delta_i \leq h$ for every $i$, since the $\delta_i$ are positive integers with product $h$, so $0 \leq b_{ij} \leq h$ for all $i, j$.
\end{proof}

\section{Class Numbers in the Polynomial Hierarchy}\label{sec:main}

We use the standard facts \cite[Section 5.4]{cohen1993course} that every class of primitive positive definite forms of discriminant $-d$ contains exactly one reduced form $(a,b,c)$, with $|b| \leq a \leq c$, $b \geq 0$ if $|b| = a$ or $a = c$, and $a \leq \sqrt{d/3}$; that reduced forms have encoding length $O(\log d)$; and that composition followed by reduction, the group operation of the form class group $\text{Cl}(-d)$, is computable in time polynomial in $\log d$. Consequently $\prod_i f_i^{v_i}$ can be computed by repeated squaring in time polynomial in $\log d$ and in the bit lengths of the exponents. The inverse of the class of a reduced form $(a,b,c)$ is the class of $(a,-b,c)$, so negative exponents are covered as well. The identity $1_G$ of $\text{Cl}(-d)$ is the class of the principal form, which is $(1,0,d/4)$ if $d \equiv 0 \pmod 4$ and $(1,1,(d+1)/4)$ if $d \equiv 3 \pmod 4$. We also use the polynomial-time computability of Hermite normal forms of integer matrices \cite{kannan1979polynomial}.

A reduced form $(a,b,c)$ of discriminant $-d$ is determined by the pair $(a,b)$, because $c = (b^2 + d)/(4a)$. With $A = \lfloor \sqrt{d/3} \rfloor$, the number of integer pairs $(a,b)$ with $1 \leq a \leq \sqrt{d/3}$ and $|b| \leq a$ is $\sum_{a=1}^{A} (2a+1) = A^2 + 2A$, and therefore
\begin{equation}\label{eq:hbound}
h(-d) \;\leq\; A^2 + 2A \;\leq\; \tfrac{d}{3} + 2\sqrt{d/3} \;\leq\; d \qquad (d \geq 3).
\end{equation}
The last inequality is equivalent to $\sqrt{d/3} \leq d/3$, that is, to $d \geq 3$.

We fix the following encodings, with $\ell = \ell(d)$. A reduced form $f = (a,b,c)$ of discriminant $-d$ is encoded by the binary string $\text{enc}(f)$ of length $2\ell$ that consists of the $\ell$-bit binary expansions, with leading zeros, of $a$ and of $a + b$; this is well defined, for the following reason. Since $d \geq 3$, we have $\sqrt{d/3} \leq d/3$, as noted after \eqref{eq:hbound}. Hence $1 \leq a \leq \sqrt{d/3} \leq d/3 \leq d$, and, because $-a \leq b \leq a$, $0 \leq a + b \leq 2a \leq 2\sqrt{d/3} \leq 2d/3 \leq d$. Both integers therefore lie in $[0, d]$, and $d < 2^{\ell}$, so each of them has an $\ell$-bit binary expansion. Given a string $u \in \{0,1\}^{2\ell}$, one decides in time polynomial in $\log d$ whether $u = \text{enc}(f)$ for a reduced form $f$ of discriminant $-d$, and computes $f$ in that case: decode $(a,b)$ from $u$, and check that $a \geq 1$, that $|b| \leq a$, that $4a$ divides $b^2 + d$, that $c = (b^2+d)/(4a)$ satisfies $a \leq c$ and $\gcd(a,b,c) = 1$, and that $b \geq 0$ if $|b| = a$ or $a = c$. All integers involved have $O(\ell)$ bits, and the test consists of a constant number of comparisons, multiplications and divisions with remainder and of two greatest common divisor computations by the Euclidean algorithm, so it runs in time polynomial in $\ell$. A vector $v = (v_1, \ldots, v_t) \in [-d,d]^t$ of integers is encoded by the binary string $\text{enc}(v)$ of length $t(\ell+1)$ that consists of the $(\ell+1)$-bit binary expansions of the integers $v_i + d \in [0, 2d]$; a string of length $t(\ell+1)$ is of the form $\text{enc}(v)$ if and only if each of its $t$ blocks represents an integer at most $2d$. A list of reduced forms or of vectors is encoded by the concatenation of the encodings of its members.

\begin{Theorem}[Class numbers in $\text{FP}^{\Sigma_2^{\text{P}}}$]\label{thm:classnumber_sigma2}
The function $d \mapsto h(-d)$, defined for $d \geq 3$ with $-d \equiv 0,1 \pmod 4$, lies in $\text{FP}^{\Sigma_2^{\text{P}}}$. In particular, if $\text{P} = \text{NP}$, then $d \mapsto h(-d)$ is computable in deterministic polynomial time.
\end{Theorem}

\begin{proof}
Let $G = \text{Cl}(-d)$, $\ell = \ell(d)$, and $h = |G|$, so that $h \leq d$ by \eqref{eq:hbound}. The algorithm does not know $h$; it uses only the bound $h \leq d$. If $h = 1$ the procedure below terminates immediately with the empty generating set and outputs $1$.

\emph{Step 1: a small generating set.} Let $S = (s_1, \ldots, s_t)$ be a list of reduced forms of discriminant $-d$, with $t \geq 0$. Since $G$ is abelian and $s_i^h = 1_G$ by Lagrange's theorem, every element of $\langle S \rangle$ equals $\prod_i s_i^{v_i}$ for some $v$ with $0 \leq v_i < h \leq d$, and every such product lies in $\langle S \rangle$. Hence a reduced form $f$ satisfies $f \notin \langle S \rangle$ if and only if $\prod_i s_i^{v_i} \neq f$ for all $v \in \{0, \ldots, d\}^t$. Let $L_1$ be the set of all triples $(d, S, w)$, where $S = (s_1, \ldots, s_t)$ is a list of reduced forms of discriminant $-d$ and $w$ is a binary string of length at most $2\ell$, such that there exists a string $u \in \{0,1\}^{2\ell}$ that has prefix $w$, is of the form $u = \text{enc}(f)$ for a reduced form $f$ of discriminant $-d$, and satisfies
\[
\forall v \in \{0, \ldots, d\}^t : \quad \textstyle\prod_i s_i^{v_i} \neq f.
\]
Thus $w$ is a prefix of the encoding of the reduced form $f$, not of an exponent vector. The string $u$ has length $2\ell$, and $v$ is written with $t\ell$ bits; both lengths are bounded by the length of the input $(d, S, w)$, in which $S$ occupies $2t\ell$ bits. The universal quantifier ranges over $(d+1)^t$ vectors and is not checked by enumeration; it is delegated to an NP oracle, as follows. The statement $f \in \langle S \rangle$ has a short certificate, namely an exponent vector $v$ with $\prod_i s_i^{v_i} = f$, so it is an NP statement; the statement $f \notin \langle S \rangle$ is its negation, and one query to an NP oracle decides it. The existential quantifier over $f$ is the nondeterministic guess of the machine, and the universal quantifier over $v$ is the negative answer of the oracle. Let $M$ be the set of all triples $(d, S, u)$, where $S = (s_1, \ldots, s_t)$ is a list of reduced forms of discriminant $-d$ and $u = \text{enc}(f)$ for a reduced form $f$ of discriminant $-d$, such that $\prod_i s_i^{v_i} = f$ for some $v \in \{0, \ldots, d\}^t$. Then $M \in \text{NP}$: the witness is $v$, written with $t\ell$ bits, which is at most the input length; the verifier checks $0 \leq v_i \leq d$, computes each $s_i^{v_i}$ by repeated squaring with at most $2\ell$ compositions followed by reduction, multiplies the $t$ results, and compares the reduced form obtained with $f$, in time polynomial in the input length. Consider the nondeterministic polynomial-time oracle machine that, on input $(d, S, w)$, verifies with the decoding test that $S$ is a list of reduced forms of discriminant $-d$, guesses $u \in \{0,1\}^{2\ell}$, rejects unless $w$ is a prefix of $u$ and $u = \text{enc}(f)$ for a reduced form $f$ of discriminant $-d$, makes the single query $(d, S, u)$ to $M$, and accepts if and only if the answer is negative. It accepts $(d, S, w)$ if and only if $(d, S, w) \in L_1$, so $L_1 \in \text{NP}^{\text{NP}} = \Sigma_2^{\text{P}}$.

For fixed $d$ and $S$, put $W_S = \{\text{enc}(f) : f \text{ reduced of discriminant } -d,\ f \notin \langle S \rangle\} \subseteq \{0,1\}^{2\ell}$. By the definition of $L_1$, $(d,S,w) \in L_1$ if and only if some element of $W_S$ has prefix $w$. Starting from $S = ()$, for which $\langle S \rangle = \{1_G\}$, we apply Lemma \ref{lem:prefix} with $N = 2\ell$ and $W = W_S$; if it outputs $\text{enc}(f)$, we append $f$ to $S$ and repeat, and if it reports $W_S = \emptyset$, we stop. Each appended $f$ lies outside $\langle S \rangle$, so $\langle S \rangle$ is a proper subgroup of $\langle S, f \rangle$ and $|\langle S, f \rangle| \geq 2|\langle S \rangle|$ by Lagrange's theorem. After $t$ forms have been appended, $2^t \leq |\langle S \rangle| \leq h$, so $t \leq \log_2 h \leq \log_2 d$ throughout. When the loop stops, $W_S = \emptyset$, that is, every reduced form lies in $\langle S \rangle$, so $\langle S \rangle = G$. Step 1 makes at most $(\log_2 d + 1)(2\ell + 1)$ queries to $L_1$.

\emph{Step 2: the relation lattice.} Let $\varphi: \mathbb{Z}^t \to G$, $\varphi(v) = \prod_i s_i^{v_i}$, and $\Lambda = \ker \varphi$. The map $\varphi$ is a homomorphism because $G$ is abelian, and it is surjective by Step 1, so $[\mathbb{Z}^t : \Lambda] = h$. Moreover $h\mathbb{Z}^t \subseteq \Lambda$, so $\Lambda$ has rank $t$. By Lemma \ref{lem:hnf}, $\Lambda$ has a basis $b_1, \ldots, b_t$ all of whose entries lie in $[0, h] \subseteq [0, d]$. This basis is used only in the analysis of Step 3; the algorithm does not compute it in advance.

\emph{Step 3: lattice completion.} For a finite list $B$ of integer vectors, membership in the lattice $\mathcal{L}(B)$ spanned by $B$ is decidable in polynomial time via Hermite normal forms \cite{kannan1979polynomial}. Let $L_2$ be the set of all tuples $(d, S, B, w)$, where $S = (s_1, \ldots, s_t)$ is a list of reduced forms of discriminant $-d$, $B$ is a finite list of vectors of $[-d,d]^t$, and $w$ is a binary string of length at most $t(\ell+1)$, such that there exists a string $u \in \{0,1\}^{t(\ell+1)}$ that has prefix $w$, is of the form $u = \text{enc}(v)$ for some $v \in [-d,d]^t$, and satisfies
\[
\varphi(v) = 1_G \quad \text{and} \quad v \notin \mathcal{L}(B).
\]
The witness $u$ is no longer than the input, $\varphi(v)$ is computed by repeated squaring, and $v \notin \mathcal{L}(B)$ is tested in polynomial time, so $L_2 \in \text{NP}$. For fixed $d$, $S$ and $B$, put $W_B = \{\text{enc}(v) : v \in \Lambda \cap [-d,d]^t,\ v \notin \mathcal{L}(B)\} \subseteq \{0,1\}^{t(\ell+1)}$; then $(d, S, B, w) \in L_2$ if and only if some element of $W_B$ has prefix $w$. Starting from $B = ()$, we apply Lemma \ref{lem:prefix} with $N = t(\ell+1)$ and $W = W_B$; if it outputs $\text{enc}(v)$, we append $v$ to $B$ and repeat, and if it reports $W_B = \emptyset$, we stop. We prove three claims.

\emph{Claim (a): every round makes progress.} By Lemma \ref{lem:prefix}, as long as $W_B \neq \emptyset$ the search outputs an element of $W_B$, that is, a vector $v \in \Lambda \cap [-d,d]^t$ with $v \notin \mathcal{L}(B)$. Hence $\mathcal{L}(B) \subsetneq \mathcal{L}(B, v) \subseteq \Lambda$ after every round, whichever element of $W_B$ the search returns. Write $r$ for the rank of $\mathcal{L}(B)$. The rank of $\mathcal{L}(B,v)$ is either $r + 1$ or $r$; no other case occurs, and the argument below uses no further property of $v$.

\emph{Claim (b): the number of rounds is at most $t + t^2\log_2(d\sqrt{t}) = O(\log^3 d)$.} For a list $B$ of vectors of $\Lambda \cap [-d,d]^t$ of rank $r$, let $V_B$ be the rational subspace spanned by $B$ and put
\[
I(B) = [\Lambda \cap V_B : \mathcal{L}(B)].
\]
Both $\mathcal{L}(B)$ and $\Lambda \cap V_B$ are lattices of rank $r$ in $V_B$, and $\mathcal{L}(B) \subseteq \Lambda \cap V_B$, so $I(B)$ is a positive integer and $I(B) = \det \mathcal{L}(B) / \det(\Lambda \cap V_B)$, where the determinant of a lattice is the square root of the Gram determinant of any of its bases. The Gram determinant of a basis of a nonzero sublattice of $\mathbb{Z}^t$ is a positive integer, so $\det(\Lambda \cap V_B) \geq 1$ and $I(B) \leq \det \mathcal{L}(B)$. Choose linearly independent vectors $b_1, \ldots, b_r$ among the members of $B$. Then $\mathcal{L}(b_1, \ldots, b_r)$ is a sublattice of $\mathcal{L}(B)$ of the same rank, so $\det \mathcal{L}(B) \leq \det \mathcal{L}(b_1, \ldots, b_r) \leq \prod_j \|b_j\| \leq (d\sqrt{t})^r$ by Hadamard's inequality, because each $b_j \in [-d,d]^t$ has Euclidean norm at most $d\sqrt{t}$. Therefore
\begin{equation}\label{eq:potential}
1 \;\leq\; I(B) \;\leq\; (d\sqrt{t})^r
\end{equation}
at every moment of the loop. Consider a round that appends $v$ without increasing the rank. Then $V_{(B,v)} = V_B$, and
\[
I(B, v) = \frac{I(B)}{[\mathcal{L}(B,v) : \mathcal{L}(B)]} \leq \frac{I(B)}{2},
\]
because $\mathcal{L}(B) \subsetneq \mathcal{L}(B,v)$ by Claim (a). The rank never decreases. Hence, during the rounds in which the rank equals a fixed value $r$, the integer $I(B)$ starts at most at $(d\sqrt{t})^r$ by \eqref{eq:potential}, is at least halved by each round that keeps the rank equal to $r$, and never drops below $1$; so at most $r\log_2(d\sqrt{t})$ rounds keep the rank equal to $r$. For $r = 0$ this number is $0$, in accordance with the fact that every vector outside $\mathcal{L}(B) = \{0\}$ increases the rank. At most $t$ rounds increase the rank. The total number of rounds is therefore at most
\[
t + \sum_{r=1}^{t} r\log_2(d\sqrt{t}) \;\leq\; t + t^2\log_2(d\sqrt{t}) \;=\; O(\log^3 d),
\]
since $t \leq \log_2 d$. In particular the loop terminates, and each of its rounds makes $t(\ell+1) + 1 = O(\log^2 d)$ queries to $L_2$.

\emph{Claim (c): when the loop stops, $\mathcal{L}(B) = \Lambda$.} The loop stops when $W_B = \emptyset$, that is, when $\Lambda \cap [-d,d]^t \subseteq \mathcal{L}(B)$. By Step 2, every vector $b_i$ of the basis of $\Lambda$ given by Lemma \ref{lem:hnf} has all its entries in $[0,d]$, hence lies in $\Lambda \cap [-d,d]^t \subseteq \mathcal{L}(B)$. Therefore $\Lambda \subseteq \mathcal{L}(B)$, and $\mathcal{L}(B) \subseteq \Lambda$ by Claim (a), so $\mathcal{L}(B) = \Lambda$; in particular $\mathcal{L}(B)$ has rank $t$.

We compute a basis of $\mathcal{L}(B) = \Lambda$ in polynomial time from the list $B$ \cite{kannan1979polynomial} and output the absolute value of the determinant of the $t \times t$ matrix formed by this basis; this equals $[\mathbb{Z}^t : \Lambda] = h$ by Step 2.

\emph{Running time.} By Step 1, $S$ has $t \leq \log_2 d$ members of $2\ell$ bits each. By Claim (b), $B$ has at most $t + t^2\log_2(d\sqrt{t}) = O(\log^3 d)$ members, each a vector of $[-d,d]^t$ encoded with $t(\ell+1) = O(\log^2 d)$ bits. Hence every query has length polynomial in $\log d$, the number of queries is polynomial in $\log d$, and the computations between queries, namely the bookkeeping of prefix search and the final determinant, take time polynomial in $\log d$. The procedure is therefore a deterministic polynomial-time oracle Turing machine. The languages $L_1$ and $L_2$ are fixed: they do not depend on $d$, which is part of each query. Since $L_1 \in \Sigma_2^{\text{P}}$ and $L_2 \in \text{NP} \subseteq \Sigma_2^{\text{P}}$, the single language $\{0x : x \in L_1\} \cup \{1x : x \in L_2\}$ is in $\Sigma_2^{\text{P}}$ and serves as the oracle. Under $\text{P} = \text{NP}$ both languages are in P.
\end{proof}

\begin{Corollary}[Class numbers under P = NP]\label{cor:pnp}
If $\text{P} = \text{NP}$, then $d \mapsto h(-d)$ is computable in deterministic polynomial time; in particular, the class number of every imaginary quadratic field $\mathbb{Q}(\sqrt{-d})$ is computable in time polynomial in $\log d$.
\end{Corollary}

\begin{proof}
Under $\text{P} = \text{NP}$, $\Sigma_2^{\text{P}} = \text{P}$, and Theorem \ref{thm:classnumber_sigma2} applies.
\end{proof}

\begin{Remark}[The oracle queries]\label{rem:queries}
Step 1 of the proof makes at most $(\log_2 d + 1)(2\ell(d) + 1) = O(\log^2 d)$ queries to the $\Sigma_2^{\text{P}}$ language $L_1$, and Step 3 makes $O(\log^5 d)$ queries to the NP language $L_2$, since each of its $O(\log^3 d)$ prefix searches makes $t(\ell(d)+1) + 1 = O(\log^2 d)$ queries. The only $\Sigma_2^{\text{P}}$ queries are those that certify that a list of reduced forms generates $\text{Cl}(-d)$. Given a generating set of $O(\log d)$ forms, for instance the one provided under GRH by \cite{bach1990explicit}, Steps 2 and 3 alone compute $h(-d)$ in $\text{FP}^{\text{NP}}$. More generally, for every list $S$ of at most $\log_2 d$ reduced forms of discriminant $-d$, generating or not, Steps 2 and 3 compute $|\langle S \rangle|$ in $\text{FP}^{\text{NP}}$: their analysis uses only that $\varphi$ maps $\mathbb{Z}^t$ onto $\langle S \rangle$ and that $|\langle S \rangle| \leq d$. The integer $d$ enters $L_1$ and $L_2$ only as an upper bound for $h$: Steps 1 to 3 remain valid when $d$ is replaced, in the exponent range $\{0, \ldots, d\}^t$ and in the box $[-d,d]^t$, by any integer $U$ with $h \leq U \leq d$ that is computable from $d$ in polynomial time, for instance $U = A^2 + 2A$ from \eqref{eq:hbound}; this replaces $\ell(d)$ by $\ell(U)$ in the lengths of the exponent and relation vectors and leaves the bounds $O(\log^2 d)$ and $O(\log^5 d)$ unchanged. Theorem \ref{thm:classnumber_sigma2} is a statement in the oracle model: each query is counted as one step, and no bound is claimed for the time needed to answer the queries without an oracle.
\end{Remark}

\begin{Remark}[Comparison with the counting bound]\label{rem:sharpP}
By the decoding test for $\text{enc}$, $h(-d)$ is the number of strings $u \in \{0,1\}^{2\ell(d)}$ such that $u = \text{enc}(f)$ for a reduced form $f$ of discriminant $-d$, so $d \mapsto h(-d)$ is a $\#\text{P}$ function and lies in $\text{FP}^{\#\text{P}}$. By Toda's theorem \cite{toda1991pp}, $\Sigma_2^{\text{P}} \subseteq \text{P}^{\#\text{P}}$, hence $\text{FP}^{\Sigma_2^{\text{P}}} \subseteq \text{FP}^{\#\text{P}}$, and Theorem \ref{thm:classnumber_sigma2} places $d \mapsto h(-d)$ in the smaller class.
\end{Remark}

\section{Application to Tunnell's Count}\label{sec:tunnell}

For a positive integer $n$ let
\[
C_n = \#\{(x,y,z) \in \mathbb{Z}^3 : n = 8x^2 + 2y^2 + 64z^2\}, \qquad D_n = \#\{(x,y,z) \in \mathbb{Z}^3 : n = 8x^2 + 2y^2 + 16z^2\}.
\]
Tunnell \cite{tunnell1983} proved that if an even square-free $n$ is congruent, then $2C_n = D_n$, and that the converse holds if the Birch--Swinnerton-Dyer conjecture holds for the curve $y^2 = x^3 - n^2x$. Both counts are $\#\text{P}$ functions of $n$: a witness is a triple $(x,y,z)$ of bit length $O(\ell(n))$, checked in polynomial time. Let $\mathcal{N} = \{n \in \mathbb{N} : n \text{ square-free},\ n \equiv 2 \pmod 8\}$.

\begin{Lemma}[Local vanishing]\label{lem:local_vanishing}
Let $n$ be an even square-free positive integer. If $n \equiv 6 \pmod 8$, then $C_n = D_n = 0$; in particular Tunnell's identity $2C_n = D_n$ holds trivially.
\end{Lemma}

\begin{proof}
Write $n = 2m$ with $m$ odd; $n \equiv 6 \pmod 8$ means $m \equiv 3 \pmod 4$. A representation $n = 8x^2 + 2y^2 + 16z^2$ gives $m = 4x^2 + y^2 + 8z^2 \equiv y^2 \pmod 4$, while $y^2 \equiv 0$ or $1 \pmod 4$, a contradiction. The same argument applies to $m = 4x^2 + y^2 + 32z^2$.
\end{proof}

\begin{Proposition}[Class-number formula]\label{prop:classnumber}
For every $n \in \mathcal{N}$,
\[
D_n = 2h(-4n),
\]
where $h(-4n)$ is the class number of $\mathbb{Q}(\sqrt{-n})$. Consequently $D_n > 0$, $D_n = O(\sqrt{n}\log n)$, and for $n \in \mathcal{N}$ Tunnell's identity $2C_n = D_n$ is equivalent to $C_n = h(-4n)$.
\end{Proposition}

\begin{proof}
Write $n = 2m$, so $m \equiv 1 \pmod 4$ is odd and square-free. Dividing $n = 8x^2 + 2y^2 + 16z^2$ by $2$ shows that $D_n = r_{(1,4,8)}(m)$, the number of triples $(y,x,z) \in \mathbb{Z}^3$ with $m = y^2 + 4x^2 + 8z^2$. Let $r_3(n)$ be the number of triples $(a,b,c) \in \mathbb{Z}^3$ with $n = a^2 + b^2 + c^2$. By Gauss's three-square theorem, in the form stated in \cite[Equation (1.1)]{bringmann2022class}, $r_3(n) = 12H(4n)$ for every positive integer $n \equiv 1, 2 \pmod 4$. A negative integer $D \equiv 0 \pmod 4$ is a fundamental discriminant if and only if $D/4$ is square-free and $D/4 \equiv 2$ or $3 \pmod 4$ \cite{cohen1993course}. Here $-4n/4 = -n$ is square-free and $-n \equiv 2 \pmod 4$, so $-4n$ is a fundamental discriminant, and $-4n \leq -8 < -4$, so $H(4n) = h(-4n)$ and
\begin{equation}\label{eq:gauss}
r_3(n) = 12h(-4n).
\end{equation}
We now prove that $r_3(n) = 6D_n$. Let $n = a^2 + b^2 + c^2$. A square is congruent to $0$, $1$ or $4$ modulo $8$, according to whether its root is divisible by $4$, odd, or congruent to $2$ modulo $4$. A sum of three such residues is congruent to $2$ modulo $8$ only if two of them are $1$ and the third is $0$: an odd number of odd squares gives an odd sum, no odd square gives a sum in $\{0, 4\}$ modulo $8$, and two odd squares together with a square congruent to $4$ give $6$. Hence exactly two of $a, b, c$ are odd and the third is divisible by $4$. Let $R$ be the set of triples $(a,b,c) \in \mathbb{Z}^3$ with $n = a^2 + b^2 + c^2$, and for $k \in \{1,2,3\}$ let $R_k$ be the subset of those whose $k$-th coordinate is even. The sets $R_1, R_2, R_3$ are pairwise disjoint with union $R$, and moving the $k$-th coordinate to the third position is a bijection $R_k \to R_3$, so $r_3(n) = |R| = 3|R_3|$. Writing $c = 4z$ shows that $|R_3| = T$, where $T$ is the number of triples $(a,b,z) \in \mathbb{Z}^3$ with $a, b$ odd and $n = a^2 + b^2 + 16z^2$; hence $r_3(n) = 3T$. The map $(a,b) \mapsto (u,v) = ((a+b)/2, (a-b)/2)$ is a bijection from the pairs of odd integers onto the pairs of integers of opposite parity, with inverse $(u,v) \mapsto (u+v, u-v)$, and $a^2 + b^2 = 2(u^2 + v^2)$. Hence $T$ is the number of triples $(u,v,z) \in \mathbb{Z}^3$ with $u, v$ of opposite parity and $m = u^2 + v^2 + 8z^2$. Each of these triples has either $u$ odd and $v$ even, or $u$ even and $v$ odd, and $(u,v,z) \mapsto (v,u,z)$ is a bijection between the two kinds, so exactly half of these triples have $u$ odd and $v$ even. Writing $u = y$, $v = 2x$ identifies the latter with the triples $(y,x,z)$ such that $y$ is odd and $m = y^2 + 4x^2 + 8z^2$. Since $m$ is odd, every representation $m = y^2 + 4x^2 + 8z^2$ has $y$ odd. Therefore $T = 2r_{(1,4,8)}(m) = 2D_n$ and $r_3(n) = 6D_n$, and \eqref{eq:gauss} gives $D_n = 2h(-4n)$.

This agrees with the identity of Bringmann and Kane \cite[Lemma 4.2]{bringmann2022class}, which states that $r_{\mathbf{a}}(m) = c_{\mathbf{a}}(m)\bigl(H(8m) - 2H(2m)\bigr)$ for every positive integer $m$ and every $\mathbf{a}$ in a list of six diagonal ternary forms that contains $\mathbf{a} = (1,4,8)$, with constants $c_{\mathbf{a}}(m)$ that depend only on a residue class of $m$ and are tabulated in \cite[Appendix B]{bringmann2022class}. For our $m$, $-2m \equiv 2 \pmod 4$ is not a discriminant, so $H(2m) = 0$, and $H(8m) = H(4n) = h(-4n)$; the identity $D_n = 2h(-4n)$ proved above is the case $c_{(1,4,8)}(m) = 2$ of that lemma. Dirichlet's class number formula $h(-4n) = \pi^{-1}\sqrt{4n}\,L(1,\chi_{-4n})$ and the elementary bound $L(1,\chi_{-4n}) = O(\log n)$ give $D_n = O(\sqrt{n}\log n)$, and $h(-4n) \geq 1$ gives $D_n > 0$. The last assertion is immediate.
\end{proof}

\begin{Corollary}[Complexity of Tunnell's count]\label{cor:tunnellcount}
The function $n \mapsto D_n$ on even square-free $n$ lies in $\text{FP}^{\Sigma_2^{\text{P}}}$. If $\text{P} = \text{NP}$, it is computable in deterministic polynomial time.
\end{Corollary}

\begin{proof}
The residue $n \bmod 8$ is read from the three low-order bits of $n$. An even square-free $n$ is of the form $2m$ with $m$ odd, so $n \equiv 2$ or $6 \pmod 8$. If $n \equiv 6 \pmod 8$ output $0$ (Lemma \ref{lem:local_vanishing}); if $n \equiv 2 \pmod 8$ output $2h(-4n)$ (Proposition \ref{prop:classnumber}), computed by Theorem \ref{thm:classnumber_sigma2} with $d = 4n$. The domain itself is decidable with one NP query: the language $\{n : \exists e \geq 2,\ e^2 \mid n\}$ of non-square-free integers is in NP, because a witness $e$ satisfies $\ell(e) \leq \ell(n)$ and is verified by one multiplication and one division; $n$ is square-free if and only if the oracle rejects $n$.
\end{proof}

\begin{Remark}[Factorization with an NP oracle]\label{rem:factoring}
The complete factorization of an integer $m \geq 2$ is also computable in $\text{FP}^{\text{NP}}$. The language $F = \{(m, k) : \exists e,\ 2 \leq e \leq k,\ e \mid m\}$ is in NP: the nondeterministic machine guesses $e$ with $\ell(e) \leq \ell(k)$ and verifies $2 \leq e \leq k$ and $e \mid m$ by one division. For fixed $m \geq 2$ the predicate $(m,k) \in F$ is monotone in $k$, false for $k = 1$ and true for $k = m$, and the least $k$ with $(m,k) \in F$ is the least divisor $p > 1$ of $m$, which is prime. Binary search on $k \in [2, m]$ finds $p$ with at most $\ell(m)$ queries: keep an interval $[k_0, k_1]$ with $(m, k_0 - 1) \notin F$ and $(m, k_1) \in F$, initially $[2, m]$, query its midpoint $k$, and replace $k_1$ by $k$ if $(m,k) \in F$ and $k_0$ by $k + 1$ otherwise, until $k_0 = k_1 = p$. Replacing $m$ by $m/p$ and repeating, at most $\log_2 m$ times, yields all prime factors with multiplicity using at most $\ell(m)^2$ queries; $m$ is square-free if and only if no prime occurs twice.
\end{Remark}

\begin{Theorem}[No exact counting reduction to $D_n$]\label{thm:nogo}
Suppose there are functions $R$, $\alpha$, $\beta$, computable in polynomial time with an NP oracle, such that for every Boolean formula $\varphi$, $R(\varphi)$ is an even square-free integer, $\alpha(\varphi) \geq 1$ and $\beta(\varphi)$ are integers, and $D_{R(\varphi)} = \alpha(\varphi)\,\#\varphi + \beta(\varphi)$. Then $\#\text{P} \subseteq \text{FP}^{\Sigma_2^{\text{P}}}$ and $\text{PH} = \Delta_3^{\text{P}}$.
\end{Theorem}

\begin{proof}
On input $\varphi$, compute $n = R(\varphi)$, $\alpha(\varphi)$ and $\beta(\varphi)$ with the NP oracle, compute $D_n$ by Corollary \ref{cor:tunnellcount}, and output $(D_n - \beta(\varphi))/\alpha(\varphi) = \#\varphi$. Every oracle used is in $\Sigma_2^{\text{P}}$, so $\#\text{SAT} \in \text{FP}^{\Sigma_2^{\text{P}}}$. Every $f \in \#\text{P}$ reduces parsimoniously to $\#\text{SAT}$, so $\#\text{P} \subseteq \text{FP}^{\Sigma_2^{\text{P}}}$, and hence $\text{P}^{\#\text{P}} \subseteq \text{P}^{\Sigma_2^{\text{P}}} = \Delta_3^{\text{P}}$. By Toda's theorem \cite{toda1991pp}, $\text{PH} \subseteq \text{P}^{\#\text{P}} \subseteq \Delta_3^{\text{P}} \subseteq \text{PH}$.
\end{proof}

\begin{Corollary}[Quantum computation of Tunnell's count]\label{cor:quantum}
Assume GRH. Then $n \mapsto D_n$ on even square-free $n$ is computable with bounded error in quantum polynomial time.
\end{Corollary}

\begin{proof}
Under GRH, $\text{Cl}(-d)$ is generated by the classes of prime forms of norm less than $6\log^2 d$ \cite{bach1990explicit}, which can be listed in polynomial time. Reduced forms give a unique encoding of group elements and the group operation is polynomial-time, so Watrous's quantum algorithm for the order of a solvable black-box group \cite{watrous2001quantum} computes $h(-d)$ with bounded error in polynomial time. Square-freeness is decided with Shor's factoring algorithm \cite{shor1997polynomial}, $n \bmod 8$ is read from the three low-order bits of $n$, and Lemma \ref{lem:local_vanishing} and Proposition \ref{prop:classnumber} give $D_n$.
\end{proof}

A numerical check of Lemma \ref{lem:local_vanishing} and Proposition \ref{prop:classnumber} is reported in Appendix \ref{app:numerics}.

\section{Relationship to Prior Work}\label{sec:related}

The bounds for black-box groups recalled in the Introduction take a generating set as part of the input \cite{babai1984complexity,babai1992bounded}. Theorem \ref{thm:classnumber_sigma2} concerns the class group of a single discriminant, given only $d$; Step 1 of its proof finds a generating set of $O(\log d)$ forms with a $\Sigma_2^{\text{P}}$ oracle, and Steps 2 and 3 compute the order of the group they generate with an NP oracle, deterministically. The subexponential bound of \cite{hafner1989rigorous} is proved under GRH, and the algorithms that do not assume GRH run in time exponential in $\log d$ \cite{cohen1993course}. Theorem \ref{thm:classnumber_sigma2} is of a different kind: it is not a bound on the running time of an algorithm without oracles, but an upper bound on the complexity class of the function $d \mapsto h(-d)$, proved without GRH and without a generating set in the input. The upper bound that follows from counting reduced forms is $\text{FP}^{\#\text{P}}$, and Theorem \ref{thm:classnumber_sigma2} lowers it to $\text{FP}^{\Sigma_2^{\text{P}}}$ (Remark \ref{rem:sharpP}). For computation without oracles, Theorem \ref{thm:classnumber_sigma2} has two consequences: a polynomial-time algorithm if $\text{P} = \text{NP}$ (Corollary \ref{cor:pnp}), and, under GRH, the computation of $h(-d)$ in $\text{FP}^{\text{NP}}$ by Steps 2 and 3 applied to the generating set of \cite{bach1990explicit} (Remark \ref{rem:queries}). Tunnell's criterion has been studied computationally on a large scale \cite{hart2010congruent}. The class-number formula for $D_n$ is derived in Proposition \ref{prop:classnumber} from Gauss's three-square theorem, and it is an instance of the class-number identities for ternary forms of Bringmann and Kane \cite{bringmann2022class}.

\section{Conclusion}\label{sec:conclusion}

The class number $h(-d)$ of every imaginary quadratic order is computable in $\text{FP}^{\Sigma_2^{\text{P}}}$, without GRH and without a given generating set, and hence in polynomial time if $\text{P} = \text{NP}$. For square-free $n \equiv 2 \pmod 8$, Tunnell's count $D_n$ equals $2h(-4n)$, so it lies in $\text{FP}^{\Sigma_2^{\text{P}}}$ on all even square-free $n$, and an exact counting reduction from $\#\text{SAT}$ to $D_n$ would collapse the polynomial hierarchy to $\Delta_3^{\text{P}}$. Two questions remain open: whether $h(-d)$ is computable in $\text{FP}^{\text{NP}}$ without GRH; and whether the other Tunnell count $C_n$, which differs from $h(-4n)$ by a coefficient of a weight-$3/2$ cusp form, lies in the polynomial hierarchy. Concerning the first question, by Remark \ref{rem:queries} the order $|\langle S \rangle|$, a divisor of $h(-d)$, is computable in $\text{FP}^{\text{NP}}$ for every list $S$ of at most $\log_2 d$ reduced forms. The equality $\langle S \rangle = \text{Cl}(-d)$ is the statement that for every reduced form $f$ there is an exponent vector $v$ with $\prod_i s_i^{v_i} = f$, a statement with a universal quantifier followed by an existential one. The proof of Theorem \ref{thm:classnumber_sigma2} uses its $\Sigma_2^{\text{P}}$ queries only to decide the negation of this statement, and it would give $h(-d) \in \text{FP}^{\text{NP}}$ if a list $S$ with $\langle S \rangle = \text{Cl}(-d)$ could be computed in $\text{FP}^{\text{NP}}$.


\section*{Acknowledgements}

The author would like to thank Iris, Marilin, Sonia, Yoselin, and Arelis for their support.


\section*{Statements and Declarations}

\subsection*{Declaration of interests}

The author declares no competing interests.

\subsection*{Funding sources}

This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\subsection*{Declaration of generative AI in scientific writing}

The author designed the results of this article, and used Claude Opus 5.5 to improve the readability of this manuscript and Claude Fable 5.2 to write the verification script \texttt{verify\_tunnell.py}; the author ran all the computations. After using this tool, the author reviewed and edited the content as needed and takes full responsibility for the content of the publication.

\subsection*{Data availability}

All numerical data used in this article are reported in Appendix \ref{app:numerics}, and the script \texttt{verify\_tunnell.py} is included in the submission.


\appendix

\section{Numerical Verification}\label{app:numerics}

The identities of Lemma \ref{lem:local_vanishing} and Proposition \ref{prop:classnumber} have been checked numerically, in exact integer arithmetic. Square-freeness of $n$ is tested by trial division. The count $D_n$ is computed by enumerating all pairs of integers $(x,z)$ with $8x^2 + 16z^2 \leq n$ and counting, for each pair, the integers $y$ with $2y^2 = n - 8x^2 - 16z^2$, by means of an integer square root. The class number $h(-4n)$ is computed by enumerating all pairs of integers $(a,b)$ with $1 \leq a \leq \sqrt{4n/3}$, $-a < b \leq a$, $b$ even and $4a \mid b^2 + 4n$, and counting those for which $c = (b^2 + 4n)/(4a)$ satisfies $c \geq a$, $\gcd(a,b,c) = 1$, and $b \geq 0$ if $a = c$; these are exactly the reduced forms of discriminant $-4n$. The equality $D_n = 2h(-4n)$ holds for all $n \in \mathcal{N}$ with $n \leq 3 \cdot 10^4$ ($3038$ integers) and for $1500$ pseudorandom $n \in \mathcal{N}$ with $n \leq 2 \cdot 10^5$, and $D_n = 0$ for every square-free $n \equiv 6 \pmod 8$ with $n \leq 2 \cdot 10^5$ ($20267$ integers). These computations are performed by the script \texttt{verify\_tunnell.py}, which was written with Claude and run by the author, and which is available in the submission.


\bibliographystyle{elsarticle-num}
\bibliography{biblio}


\end{document}